\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Clocks inside a star: the tilt of the Flamm embedding times the focusing of radial light},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Clocks inside a star: the tilt of the Flamm embedding times the
focusing of radial light}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{November 2026}

\begin{document}
\maketitle
\begin{abstract}
In a static, spherically symmetric star the rate of a clock at radius
\(r\) is the lapse \(N(r)\). Writing \(N\) as \(\sqrt{1 - 2Gm(r)/r}\)
times a redshift factor is standard; we show that each of the two
factors can be read from a picture. The first is the tilt of Flamm's
embedding of the spatial slice: the cosine of the angle between the
embedded slice's normal and the axis of the embedding,
\(\sqrt{1 - 2Gm(r)/r}\). It depends only on the mass inside \(r\). The
second is the focusing of radial light between \(r\) and the surface,
\(F = \exp\big(-4\pi G\int_r^R r'g_{rr}(\rho + p_r)\,dr'\big)\), which
is the null--null component of Einstein's equation integrated along a
radial ray. The tilt alone is the lapse where \(\rho + p_r = 0\)
throughout, as in the Schwarzschild, Reissner--Nordström, de Sitter and
Kottler solutions; where it vanishes only locally, as inside a hollow
shell, the two differ by a constant factor. Inside ordinary matter
clocks run slower than the tilt says, and at the centre of any regular
star the whole redshift is focusing. At Newtonian order the tilt is the
potential of the inner mass and the focusing is that of the outer
shells, which put no slope in the embedding but still slow the clocks.
The embedding's departure from a round sphere is the tidal field. For
the uniform star everything is in closed form, and Buchdahl's bound
\(2GM/R < 8/9\) is the condition that its optical geometry, a space of
constant curvature \((9\cos^2\chi_R - 1)/4\mathcal A^2\), be positively
curved. Tolman's solution VII, also in closed form, is worked as a
non-uniform example.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.24322811}{10.5281/zenodo.24322811},
with its verification scripts (tests 600, 601 and 602) and run log.
Appendix V indexes every displayed result against the check that
verifies it and discloses the use of AI systems. The author's other work
is archived at concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{The picture and its limit.} The embedding diagram is the
standard picture of a curved spatial geometry. For the Schwarzschild
exterior, the equatorial plane of a static slice embeds in Euclidean
three-space as Flamm's paraboloid (Flamm 1916), and for a star the
paraboloid is capped by the embedded interior; for uniform density the
cap is part of a round sphere (Schwarzschild 1916; Misner, Thorne and
Wheeler 1973, ch.~23). Students are told, correctly, that the diagram
shows space and not time: it says nothing about clocks. Yet in vacuum
the diagram does contain the clocks. The slope of the paraboloid obeys
\(1 + z'^2 = g_{rr}\), so the cosine of its angle to the horizontal is
\(g_{rr}^{-1/2}\). In Schwarzschild \(g_{tt}g_{rr} = -1\), and this
cosine is exactly the lapse \(\sqrt{1 - 2GM/r}\), the factor by which a
static clock at \(r\) runs slow.

That coincidence fails inside matter, and the reason is structural. The
spatial slice of a static star knows the density and nothing else: the
constraint equation fixes \(g_{rr} = (1 - 2Gm/r)^{-1}\) from
\(m(r) = \int_0^r4\pi r'^2\rho\,dr'\). The pressure appears in no
embedding, and the pressure changes the clocks. So no rule read off one
picture of space can give the clocks inside a star. This paper says
exactly what is missing, and what it is.

\textbf{What is known.} The condition for the vacuum coincidence is
known. Jacobson (2007) showed that \(g_{tt}g_{rr} = -1\) for a static
spherical metric if and only if the radial null--null component of the
Ricci tensor vanishes, that is, iff \(T_{ab}k^ak^b = 0\) for radial null
\(k\), which for the stress tensor
\(\mathrm{diag}(-\rho, p_r, p_t, p_t)\) is \(\rho + p_r = 0\). The
integrated form is also standard. The lapse and the mass function are
the usual pair of unknowns (the ``redshift function'' and ``shape
function'' of Morris and Thorne 1988), and writing
\(N = e^{-\phi}\sqrt{1 - 2Gm/r}\), Einstein's equations make \(\phi'\)
proportional to \(r(\rho + p_r)/(1 - 2Gm/r)\); Visser (1992) uses this
form for black holes surrounded by matter. The optical geometry of a
static metric, the spatial metric divided by \(N^2\), in which light
rays are geodesics, is due to Abramowicz, Carter and Lasota (1988), and
has been used for compact stars (Abramowicz et al. 1997).

\textbf{What is new.} This paper gives the two factors their geometric
meaning and draws out what follows.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(N = N_{\rm tilt}\,F\) (Theorem 3.2). The first factor is the tilt of
  the Flamm embedding, set by the mass inside \(r\). The second is the
  focusing of radial light, \(F = E\,d\lambda/dr\) along a radial null
  geodesic of Killing energy \(E\), set by \(\rho + p_r\) between \(r\)
  and the surface. The identity is the null--null component of
  Einstein's equation, \(R_{kk} = 8\pi G\,T_{kk}\), integrated along a
  radial ray; it is the form of the equation that Jacobson (1995)
  derives from the thermodynamics of local horizons.
\item
  Clocks inside matter run slower than the tilt says, and the central
  redshift of any regular star is all focusing, because the embedding is
  level at the centre (Corollary 3.4).
\item
  At Newtonian order the tilt is the potential of the mass inside \(r\)
  and the focusing is the potential of the shells outside \(r\). The
  outer shells exert no force at \(r\) and put no slope in the embedding
  there, but they still slow the clocks (Proposition 4.1, Remark 4.2).
\item
  The other half of the embedding's shape, its bending away from a round
  sphere, is the tidal field (Proposition 2.2).
\item
  For the uniform star everything is closed form, and Buchdahl's bound
  is the sign of the optical curvature (Proposition 5.4). Tolman's
  solution VII is a closed-form non-uniform example (§6).
\end{enumerate}

Sections 2--6 are exact statements in general relativity: a reading of
the static star that can be drawn, taught and checked. Section 7 gives
the tilt's origin in flat four-space {[}W4{]}, and shows the same
focusing factor weighting frame dragging inside a rotating star
{[}R3{]}. Every displayed result is checked by a script deposited with
the paper (Appendix V).

\textbf{Conventions.} Signature \((-,+,+,+)\) and \(c = 1\). Curvature
is signed by \([\nabla_c, \nabla_d]V^a = R^a{}_{bcd}V^b\) and
\(R_{bd} = R^a{}_{bad}\) (Misner, Thorne and Wheeler), so a round sphere
has \(R_{\hat\theta\hat\phi\hat\theta\hat\phi} > 0\) and Schwarzschild
has \(C_{\hat t\hat r\hat t\hat r} = -2GM/r^3\). The metric is
\[ds^2 = -N(r)^2\,dt^2 + g_{rr}(r)\,dr^2 + r^2\,d\Omega^2, \qquad g_{rr} = \Big(1 - \frac{2Gm(r)}{r}\Big)^{-1}, \tag{1.1}\]
which defines the mass function \(m(r)\). We work in the static region
\(r > 2Gm(r)\). The stress tensor is
\(T^a{}_b = \mathrm{diag}(-\rho, p_r, p_t, p_t)\); a perfect fluid has
\(p_r = p_t = p\). The \(tt\) and \(rr\) components of Einstein's
equation are
\[m' = 4\pi r^2\rho, \qquad 8\pi G\,p_r = \Big(1 - \frac{2Gm}{r}\Big)\frac{2N'}{rN} - \frac{2Gm}{r^3}. \tag{1.2}\]
The star has surface \(R\), vacuum outside, and \(N \to 1\) at infinity,
so that \(m = M\) and \(N = \sqrt{1 - 2GM/r}\) for \(r \ge R\)
(Birkhoff's theorem).

\hypertarget{the-slice-and-its-embedding}{%
\subsection{2. The slice and its
embedding}\label{the-slice-and-its-embedding}}

\textbf{Lemma 2.1 (the Flamm embedding and its tilt).} \emph{Suppose
\(m \ge 0\) on an interval of the static region, and define
\(\alpha(r) \in [0, \pi/2)\) by \(\sin^2\alpha = 2Gm(r)/r\). The map}
\[X(r, \omega) = \big(r\,\omega,\ z(r)\big) \in \mathbb R^4, \qquad \omega \in S^2, \qquad z' = \tan\alpha,\]
\emph{is an isometric embedding of the slice
\(g_{rr}\,dr^2 + r^2d\Omega^2\) as a hypersurface of revolution about
the \(x^4\)-axis. Its unit normal
\(n = (-\sin\alpha\,\omega, \cos\alpha)\) makes the angle \(\alpha\)
with the axis, so the tilt}
\[N_{\rm tilt} := \cos\alpha = \sqrt{1 - \frac{2Gm(r)}{r}} = g_{rr}^{-1/2}. \tag{2.1}\]
\emph{Its principal curvatures are \(\kappa_{\rm mer} = (\sin\alpha)'\)
along the meridian and \(\kappa_{\rm sph} = \sin\alpha/r\) (twice) along
the spheres, and the Gauss equation reads}
\[\kappa_{\rm sph}^2 = K_\perp = \frac{2Gm}{r^3}, \qquad \kappa_{\rm mer}\kappa_{\rm sph} = K_\parallel = 4\pi G\rho - \frac{Gm}{r^3}, \tag{2.2}\]
\emph{where \(K_\perp\) and \(K_\parallel\) are the slice's sectional
curvatures on planes tangent to the spheres and on planes containing the
radial direction.}

\emph{Proof.} \(\partial_rX = (\omega, z')\), and the derivatives along
\(S^2\) are \(r\) times unit tangent vectors of \(S^2\), orthogonal to
\(\omega\) and to the axis. So the induced metric is
\((1 + z'^2)\,dr^2 + r^2d\Omega^2 = \sec^2\alpha\,dr^2 + r^2d\Omega^2\),
and \(\sec^2\alpha = (1 - 2Gm/r)^{-1} = g_{rr}\). The vector \(n\) is a
unit vector orthogonal to \(\partial_rX = (\omega, \tan\alpha)\) and to
\(\partial_\omega X\). The principal curvatures of a hypersurface of
revolution with profile \((r, z(r))\) are the profile's curvature
\(z''/(1 + z'^2)^{3/2} = (\sin\alpha)'\) and
\(z'/(r\sqrt{1 + z'^2}) = \sin\alpha/r\). For (2.2),
\(\sin^2\alpha = 2Gm/r\) and \(m' = 4\pi r^2\rho\) give
\(\kappa_{\rm sph}^2 = 2Gm/r^3\) and
\(\kappa_{\rm mer}\kappa_{\rm sph} = \tfrac12(\sin^2\alpha)'/r = G(m'r - m)/r^3\);
the intrinsic sectional curvatures of the metric
\((1 - 2Gm/r)^{-1}dr^2 + r^2d\Omega^2\) are the same. \(\square\)

The equatorial section \(\theta = \pi/2\) is the surface \(z(r)\) in
\(\mathbb R^3\), the usual embedding diagram, with the same profile and
the same angle \(\alpha\). For \(m = M\) the profile is Flamm's
paraboloid \(z = \sqrt{8GM(r - 2GM)}\), and \(\alpha\) reaches \(\pi/2\)
at \(r = 2GM\), where the diagram turns vertical. Where \(m < 0\), as
deep inside the Reissner--Nordström solution, \(g_{rr} < 1\) and the
slice does not embed this way in Euclidean space; the theorem of §3 does
not use the embedding, and in that region \(N_{\rm tilt}\) is simply
\(g_{rr}^{-1/2}\).

The point to hold is that \textbf{the tilt at \(r\) depends on \(m(r)\)
alone.} It does not see the pressure, and it does not see the matter
outside \(r\).

\textbf{Proposition 2.2 (tides as the embedding's departure from a round
sphere).} \emph{For the static metric (1.1), the radial component of the
Weyl tensor in the static orthonormal frame is}
\[C_{\hat t\hat r\hat t\hat r} = \tfrac23\,(K_\parallel - K_\perp) + \tfrac{8\pi G}{3}\,(p_t - p_r). \tag{2.3}\]
\emph{For isotropic pressure, by (2.2),}
\[C_{\hat t\hat r\hat t\hat r} = \tfrac23\,\kappa_{\rm sph}(\kappa_{\rm mer} - \kappa_{\rm sph}) = \tfrac{8\pi G}{3}\,(\rho - \bar\rho), \qquad \bar\rho = \frac{3m(r)}{4\pi r^3}. \tag{2.4}\]
\emph{So the Weyl part of the tidal field vanishes at \(r\) exactly
where the embedding is umbilic, locally a round sphere, which is where
the local density equals the mean density inside \(r\).}

\emph{Proof.} The slice \(t = \text{const}\) of a static metric has
vanishing extrinsic curvature, so the spatial components of the
four-dimensional Riemann tensor are those of the slice:
\(R_{\hat\theta\hat\phi\hat\theta\hat\phi} = K_\perp\) and
\(R_{\hat r\hat\theta\hat r\hat\theta} = K_\parallel\). The Weyl tensor
is trace-free; with spherical symmetry its traces give
\(C_{\hat t\hat\theta\hat t\hat\theta} = -\tfrac12C_{\hat t\hat r\hat t\hat r}\),
\(C_{\hat r\hat\theta\hat r\hat\theta} = \tfrac12C_{\hat t\hat r\hat t\hat r}\)
and
\(C_{\hat\theta\hat\phi\hat\theta\hat\phi} = -C_{\hat t\hat r\hat t\hat r}\).
Subtracting the decompositions of the two spatial Riemann components
into Weyl and Ricci parts gives
\(K_\parallel - K_\perp = \tfrac32C_{\hat t\hat r\hat t\hat r} + \tfrac12(R_{\hat r\hat r} - R_{\hat\theta\hat\theta})\),
and Einstein's equation gives
\(R_{\hat r\hat r} - R_{\hat\theta\hat\theta} = 8\pi G(p_r - p_t)\). For
(2.4), (2.2) gives \(K_\parallel - K_\perp = 4\pi G\rho - 3Gm/r^3\).
\(\square\)

The relation of the radial Weyl component to the density contrast
\(\rho - \bar\rho\) and to the anisotropy \(p_t - p_r\) is known
(Herrera, Di Prisco, Ospino and Fuenmayor 2001); what (2.3)--(2.4) add
is its reading as the embedding's departure from umbilicity.

In vacuum \(\kappa_{\rm mer} = -\tfrac12\kappa_{\rm sph}\): the
meridians of Flamm's paraboloid bend the other way from its circles of
latitude, which is its saddle shape, and (2.4) is \(-2GM/r^3\), the
familiar radial stretching of the Schwarzschild field. So the embedding
carries two readings. Its slope carries the inner mass, and with it the
clocks in vacuum. Its bending carries the tides.

\emph{Checks.} Lemma 2.1, including the Gauss equation against the
intrinsic curvature of (1.1) and the controls \(m = 0\) (flat) and
\(m = M\) (Flamm's paraboloid), is checked symbolically
(\texttt{test\_600} P1). Proposition 2.2 is checked from the full
curvature tensor of (1.1) with \(N\) and \(m\) arbitrary:
\(C_{\hat t\hat r\hat t\hat r} - \tfrac23(K_\parallel - K_\perp)\) is
\(8\pi G/3\) times \(p_t - p_r\), and the Schwarzschild value is
\(-2GM/r^3\) (\texttt{test\_600} P5).

\hypertarget{radial-light-and-the-factorisation}{%
\subsection{3. Radial light and the
factorisation}\label{radial-light-and-the-factorisation}}

\textbf{Lemma 3.1 (radial light).} \emph{Let \(k = d/d\lambda\) be
tangent to a future-directed radial null geodesic of (1.1), with Killing
energy \(E = N^2\,dt/d\lambda > 0\). Then
\(dr/d\lambda = \pm E/(N\sqrt{g_{rr}})\) and}
\[\frac{d^2r}{d\lambda^2} = -\frac{E^2}{N^2g_{rr}}\,\big(\ln N\sqrt{g_{rr}}\big)', \qquad
R_{ab}k^ak^b = \frac{2E^2}{rN^2g_{rr}}\,\big(\ln N\sqrt{g_{rr}}\big)' = -\frac2r\frac{d^2r}{d\lambda^2}. \tag{3.1}\]
\emph{The last equality is Raychaudhuri's equation
\(d\theta/d\lambda = -\tfrac12\theta^2 - R_{ab}k^ak^b\) for the
expansion \(\theta = (2/r)\,dr/d\lambda\) of the congruence of radial
rays leaving a sphere, which has no shear or twist. Einstein's equation
along \(k\) is}
\[R_{ab}k^ak^b = 8\pi G\,T_{ab}k^ak^b = 8\pi G\,(\rho + p_r)\,\frac{E^2}{N^2}. \tag{3.2}\]

\emph{Proof.} The null condition \(-N^2\dot t^2 + g_{rr}\dot r^2 = 0\)
with \(\dot t = E/N^2\) gives \(\dot r\). Differentiating,
\(\ddot r = \dot r\,d\dot r/dr\), which is the first of (3.1); it agrees
with the radial geodesic equation. The Ricci component is computed from
(1.1). For (3.2),
\(T_{ab}k^ak^b = \rho N^2\dot t^2 + p_rg_{rr}\dot r^2\), and
\(R_{ab}k^ak^b = G_{ab}k^ak^b\) because \(k\) is null. \(\square\)

\textbf{Theorem 3.2 (the lapse is the tilt times the focusing).}
\emph{For every static spherically symmetric metric (1.1), with any
stress tensor \(\mathrm{diag}(-\rho, p_r, p_t, p_t)\),}
\[\big(\ln N\sqrt{g_{rr}}\big)' = 4\pi G\,r\,g_{rr}\,(\rho + p_r). \tag{3.3}\]
\emph{Define the focusing of radial light
\(F(r) := E\,\lvert d\lambda/dr\rvert\), taken along any radial null
geodesic through \(r\), ingoing or outgoing; it does not depend on
which, nor on the normalisation of \(\lambda\). Then
\(F = N\sqrt{g_{rr}}\), and}
\[N = N_{\rm tilt}\,F, \qquad F(r) = \exp\Big(-4\pi G\int_r^R r'\,g_{rr}\,(\rho + p_r)\,dr'\Big), \tag{3.4}\]
\emph{with \(F = 1\) on and outside the surface.}

\emph{Proof.} By (1.2),
\(8\pi G(\rho + p_r) = 2Gm'/r^2 + (1 - 2Gm/r)\,2N'/(rN) - 2Gm/r^3\). On
the other hand \((\ln\sqrt{g_{rr}})' = (Gm'/r - Gm/r^2)/(1 - 2Gm/r)\).
Adding \(N'/N\) and multiplying by \(2(1 - 2Gm/r)/r\) gives the same
expression, which is (3.3). Equivalently, (3.3) is (3.1) set equal to
(3.2). By Lemma 3.1, \(E\,d\lambda/dr = N\sqrt{g_{rr}}\). Outside the
star \(N\sqrt{g_{rr}} = 1\), and integrating (3.3) inwards from \(R\)
gives (3.4). \(\square\)

The name is earned as follows. \(F\) measures how far the areal radius
\(r\) is from being an affine parameter along radial light:
\(\lvert dr/d\lambda\rvert = E/F\). Where \(\rho + p_r = 0\), radial
rays are unfocused (by (3.1)--(3.2), \(d^2r/d\lambda^2 = 0\)) and \(F\)
is constant. Where \(\rho + p_r > 0\), Raychaudhuri's equation focuses
the rays, and \(F\) records the accumulated focusing between \(r\) and
the surface.

\textbf{Corollary 3.3 (when the tilt is the whole lapse).} \emph{On an
interval of the static region, \(N/N_{\rm tilt} = F\) is constant if and
only if \(\rho + p_r = 0\) there. It equals \(1\), so that
\(N = N_{\rm tilt}\), when \(\rho + p_r = 0\) also holds between the
interval and the place where the static Killing vector is normalised,
and in particular wherever \(\rho + p_r = 0\) throughout. That is so for
the following, in each of which \(N^2 = 1/g_{rr} = f(r)\):}

\begin{itemize}
\tightlist
\item
  \emph{Schwarzschild, \(f = 1 - 2GM/r\), in vacuum;}
\item
  \emph{Reissner--Nordström, \(f = 1 - 2GM/r + GQ^2/r^2\), with the
  Maxwell stress of the radial field \(F_{tr} = Q/r^2\),
  \(T^a{}_b = (Q^2/8\pi r^4)\,\mathrm{diag}(-1, -1, 1, 1)\), whose
  radial tension equals its energy density;}
\item
  \emph{the static patch of de Sitter, \(f = 1 - H^2r^2\), and Kottler's
  solution, \(f = 1 - 2GM/r - \Lambda r^2/3\), with
  \(T^a{}_b = -(\Lambda/8\pi G)\,\delta^a{}_b\) (\(\Lambda = 3H^2\) the
  cosmological constant).}
\end{itemize}

\emph{In each, \(N = \cos\alpha\) exactly.}

\emph{Proof.} By (3.3), \(F\) is constant on an interval exactly where
\(\rho + p_r = 0\) there. Where \(N = N_{\rm tilt}\), \(F = 1\). If
\(\rho + p_r = 0\) from the interval to the place where the Killing
vector is normalised, \(F\) keeps there the value it has at that place,
which is \(1\). In the four solutions \(\rho + p_r = 0\) everywhere, and
the Killing vector is normalised by \(N^2 = f\): at infinity in the
asymptotically flat cases, at the centre for de Sitter, and by the
choice of time coordinate in Kottler, which has neither a regular centre
nor an asymptotically flat infinity. The stress tensors listed are
computed from (1.1). \(\square\)

Where \(\rho + p_r = 0\) holds only locally, the tilt falls short by a
constant. Inside a hollow shell, for instance, \(m = 0\), the slice is
flat and \(N_{\rm tilt} = 1\), while \(N = F\) is a constant below one,
set by the shell's focusing: the clocks run slow although space there is
flat. This is the relativistic form of the outer shells of §4.

This is Jacobson's (2007) condition, read on the embedding. In de
Sitter, \(m = H^2r^3/2G\) and the slice is a hemisphere of the round
three-sphere of radius \(1/H\); the clocks are the cosine of its tilt,
and the cosmological horizon is its equator, where the embedding is
vertical. In Schwarzschild the horizon is the throat of Flamm's
paraboloid, where the embedding is again vertical. A negative example
makes the point: the Einstein static universe has \(N = 1\) and
\(g_{rr} = (1 - r^2/a^2)^{-1}\), so \(N \ne N_{\rm tilt}\), and indeed
\(\rho + p = 1/(4\pi Ga^2) > 0\).

\textbf{Corollary 3.4 (clocks inside matter run slow of the tilt).}
\emph{If \(\rho + p_r \ge 0\) on \([r, R]\), then \(F(r) \le 1\) and
\(N(r) \le N_{\rm tilt}(r)\), with equality only if \(\rho + p_r = 0\)
on \([r, R]\). If the star is regular at the centre, \(m(r) = O(r^3)\),
then \(N_{\rm tilt}(0) = 1\), the embedding is level there, and}
\[N(0) = F(0) = \exp\Big(-4\pi G\int_0^R r\,g_{rr}\,(\rho + p_r)\,dr\Big): \tag{3.5}\]
\emph{the whole central redshift is focusing.}

\emph{Proof.} (3.4), and \(2Gm/r \to 0\) at the centre. \(\square\)

\emph{Checks.} Lemma 3.1 is checked symbolically for arbitrary \(N(r)\)
and \(g_{rr}(r)\): the geodesic equation, the Ricci component from the
full curvature tensor, Raychaudhuri's equation and \(T_{kk}\)
(\texttt{test\_600} P2). Theorem 3.2 for arbitrary \(N(r)\), \(m(r)\)
(\texttt{test\_600} P3), and on the two stars of §§5--6
(\texttt{test\_601} P3; \texttt{test\_602} P3, to \(10^{-41}\)).
Corollary 3.3 in all four solutions, with Reissner--Nordström checked as
an Einstein--Maxwell solution, and the Einstein static universe as the
negative control (\texttt{test\_600} P4); its local form on a hollow
shell, flat inside with \(N = F < 1\) constant (\texttt{test\_600} P7).
Corollary 3.4 on the uniform star and on Tolman VII (\texttt{test\_601}
P3--P4; \texttt{test\_602} P3).

\hypertarget{newtons-potential-inner-mass-and-outer-shells}{%
\subsection{4. Newton's potential: inner mass and outer
shells}\label{newtons-potential-inner-mass-and-outer-shells}}

\textbf{Proposition 4.1 (the Newtonian split).} \emph{In the weak-field
limit, \(Gm/r \ll 1\) and \(p \ll \rho\),}
\[\ln N_{\rm tilt} = -\frac{Gm(r)}{r} + O(G^2), \qquad \ln F = -4\pi G\int_r^R\rho(r')\,r'\,dr' + O(G^2). \tag{4.1}\]
\emph{The first is the potential at \(r\) of the mass inside \(r\), and
the second is the potential at \(r\) of the shells outside \(r\). Their
sum is Newton's potential \(\Phi(r)\) for every density profile: it
solves \(r^{-2}(r^2\Phi')' = 4\pi G\rho\) with \(\Phi(R) = -GM/R\), and
its gradient \(\Phi' = Gm(r)/r^2\) comes from the inner mass alone.}

\emph{Proof.} \(\ln N_{\rm tilt} = \tfrac12\ln(1 - 2Gm/r)\). In (3.4),
\(g_{rr} = 1 + O(G)\) and hydrostatic equilibrium makes \(p\) of order
\(G\), so \(\rho + p_r = \rho + O(G)\). A sphere of mass \(m(r)\) acts
at its surface as a point mass, and a shell of mass
\(4\pi r'^2\rho\,dr'\) at radius \(r' > r\) contributes
\(-G\cdot4\pi r'\rho\,dr'\) throughout its interior. Differentiating,
\(\Phi' = (-4\pi G\rho r + Gm/r^2) + 4\pi G\rho r = Gm/r^2\).
\(\square\)

\textbf{Remark 4.2 (the outer shells put no slope in the embedding).}
Newton's shell theorem says the shells outside \(r\) exert no force at
\(r\). They also leave the slope of the embedding at \(r\) untouched: by
Lemma 2.1 the tilt at \(r\) sees only \(m(r)\). But their potential is
not zero, and it slows the clocks. That is the factor \(F\). Two
consequences are worth stating.

\begin{itemize}
\tightlist
\item
  Outside a body there are no outer shells, which is why the tilt is the
  whole of Newton's potential in vacuum.
\item
  Inside a body the tilt's potential is not a potential for the force.
  For uniform density, \(\Phi_{\rm in} = -Gm(r)/r = -GMr^2/R^3\): it is
  zero at the centre, where Newton's potential is \(-3GM/2R\), and its
  gradient would give a force \(+2GMr/R^3\), outward and twice the size
  of the true one. The outer shells' term,
  \(\Phi_{\rm out} = -(3GM/2R^3)(R^2 - r^2)\), repairs both. The exact
  clock rate of §5 expands to \(\ln N = -GM(3R^2 - r^2)/2R^3 + O(G^2)\),
  which is the sum.
\end{itemize}

\emph{Checks.} The split and Poisson's equation for an arbitrary
density, and the expansion of the tilt (\texttt{test\_600} P6). The
uniform star, from its exact lapse: the first-order terms of
\(\ln N_{\rm tilt}\) and \(\ln F\) separately, and the tilt's outward
force (\texttt{test\_601} P7). Tolman VII from its exact lapse: at
compactness \(2GM/R = 10^{-4}\) and \(10^{-5}\), the deviations of
\(\ln N\), \(\ln N_{\rm tilt}\) and \(\ln F\) from \(\Phi\),
\(\Phi_{\rm in}\) and \(\Phi_{\rm out}\) fall by a factor of \(100.0\),
as \(O(G^2)\) requires (\texttt{test\_602} P4).

\hypertarget{the-uniform-star}{%
\subsection{5. The uniform star}\label{the-uniform-star}}

\textbf{Proposition 5.1 (the uniform star in closed form).} \emph{Let
\(\rho\) be constant, and put \(\mathcal A = (3/8\pi G\rho)^{1/2}\),
\(r = \mathcal A\sin\chi\) and \(\sin^2\chi_R = R^2/\mathcal A^2\).
Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{The slice inside the star is the cap \(\chi \le \chi_R\) of the
  round three-sphere of radius \(\mathcal A\), with scalar curvature
  \(6/\mathcal A^2 = 16\pi G\rho\). Its tilt is
  \(\cos\alpha = \cos\chi\), and at the surface it matches the
  exterior's, \(\cos\chi_R = \sqrt{1 - 2GM/R}\); so
  \(\sin^2\chi_R = 2GM/R\).}
\item
  \emph{Schwarzschild's interior solution is}
  \[N = \tfrac12\,(3\cos\chi_R - \cos\chi), \qquad p = \rho\,\frac{\cos\chi - \cos\chi_R}{3\cos\chi_R - \cos\chi}. \tag{5.1}\]
\item
  \emph{The focusing is}
  \[F = \frac{3\cos\chi_R - \cos\chi}{2\cos\chi}, \qquad 1 - F = \frac32\,\frac{\cos\chi - \cos\chi_R}{\cos\chi}, \tag{5.2}\]
  \emph{which is less than one everywhere inside, and
  \((\rho + p)\,N = \rho\cos\chi_R\) is constant.}
\end{enumerate}

\emph{Proof.} (1) \(Gm = 4\pi G\rho r^3/3 = r^3/2\mathcal A^2\), so
\(g_{rr} = (1 - r^2/\mathcal A^2)^{-1}\), the round metric in the chart
\(r = \mathcal A\sin\chi\), and \(\sin\alpha = r/\mathcal A\): the
profile is a circle. (2) is Schwarzschild's (1916); it satisfies
Einstein's equations with \(p(R) = 0\), \(N(R) = \cos\chi_R\), and
\(N'(R)\) equal to the exterior's. (3) follows from (2) and
\(N_{\rm tilt} = \cos\chi\). For uniform density, hydrostatic
equilibrium \(p' = -(\rho + p)N'/N\) gives \(((\rho + p)N)' = 0\).
\(\square\)

\textbf{Corollary 5.2 (Buchdahl's bound at uniform density).} \emph{The
centre's clock runs at} \[N(0) = F(0) = \tfrac12\,(3\cos\chi_R - 1),\]
\emph{which is positive iff \(\cos\chi_R > 1/3\), that is, iff
\(2GM/R < 8/9\). At the bound the central pressure
\(p(0) = \rho(1 - \cos\chi_R)/(3\cos\chi_R - 1)\) diverges.}

Buchdahl (1959) proved \(2GM/R < 8/9\) for every static perfect-fluid
star whose density does not increase outwards, and the uniform star
approaches the bound. In this reading the slowing of the centre's clock
is all focusing, since the embedding is level there, and at the bound
the focusing stops it. At \(2GM/R = 4/15\), for example, the centre runs
at \(N(0) = (3\sqrt{11/15} - 1)/2 = 0.7845\), where the tilt alone would
say \(1\).

The bound has a second reading, in the optical geometry, the metric
\(g_{rr}dr^2/N^2 + r^2d\Omega^2/N^2\) in which static light rays are
geodesics (Abramowicz, Carter and Lasota 1988). We use one standard fact
about conformal metrics.

\textbf{Lemma 5.3.} \emph{Let \(g_0\) be the unit round metric on
\(S^3 \subset \mathbb R^4\), and \(u = A - B\cos\chi > 0\) the
restriction of an affine function. Then \(g_0/u^2\) has constant
sectional curvature \(A^2 - B^2\).}

\emph{Proof.} For \(g = u^{-2}g_0\) with
\(\mathrm{Hess}_0u = \varphi\,g_0\), the sectional curvature is
\(K = u^2K_0 + 2u\varphi - \lvert\nabla u\rvert_0^2\), for every plane.
On the unit sphere the restriction of a linear function \(b\cdot x\) has
\(\mathrm{Hess}_0(b\cdot x) = -(b\cdot x)\,g_0\), so
\(\varphi = -(u - A)\), and
\(\lvert\nabla u\rvert^2 = B^2 - (u - A)^2\). Then
\(K = u^2 - 2u(u - A) - B^2 + (u - A)^2 = A^2 - B^2\). \(\square\)

\textbf{Proposition 5.4 (Buchdahl's bound as positive optical
curvature).} \emph{The optical geometry of the uniform star is
\(\mathcal A^2g_0/(A - B\cos\chi)^2\) on the cap, with
\(A = \tfrac32\cos\chi_R\) and \(B = \tfrac12\). It has constant
curvature}
\[K = \frac{A^2 - B^2}{\mathcal A^2} = \frac{9\cos^2\chi_R - 1}{4\mathcal A^2}. \tag{5.3}\]
\emph{So \(K > 0\) iff \(2GM/R < 8/9\), and \(K = 0\) exactly when the
centre's clock stops. Beyond the bound, the formal solution (5.1) has
\(K < 0\), and its lapse vanishes on the sphere
\(\cos\chi = 3\cos\chi_R\), inside the matter.}

\emph{Proof.} Lemma 5.3, and (5.1). \(\square\)

So below the bound, light inside a uniform star travels as on a round
three-sphere; at the bound, as in flat space; and beyond it, as in
hyperbolic space, where the static solution has a zero of the lapse
inside the matter and no static star exists. That the uniform star's
interior optical geometry is round was found by Abramowicz et
al.~(1997), in its equatorial section; what is added here is its
curvature (5.3) and the sign of that curvature.

\textbf{Remark 5.5 (conformal flatness).} The interior metric
\(-(A - B\cos\chi)^2dt^2 + \mathcal A^2g_0\) has vanishing Weyl tensor
for every \(A\) and \(B\). This agrees with Proposition 2.2: at uniform
density \(\rho = \bar\rho\) and the embedding is a round cap, umbilic
everywhere. Explicit conformally flat coordinates for the
constant-density star are constructed by Shankar and Whiting (2007).

\emph{Checks.} The background is asserted first: the unit three-sphere
has \(R = 6\) and the cap \(6/\mathcal A^2\) (\texttt{test\_601} P1).
Then: the circle profile and the matched tilt (P1); all ten components
of Einstein's equation for (5.1), and the boundary conditions (P2);
(5.2) and \((\rho + p)N = \rho\cos\chi_R\) (P3); Corollary 5.2,
including the exact value at \(2GM/R = 4/15\) (P4); Lemma 5.3 from the
Ricci tensor of \(g_0/u^2\) with \(A\) and \(B\) symbolic, with the
flat-space controls \(u = (1 \pm \lvert x\rvert^2)/2\) (unit sphere and
hyperbolic space), and Proposition 5.4 (P5); Remark 5.5, every component
of the Weyl tensor (P6).

\hypertarget{a-non-uniform-star-tolmans-solution-vii}{%
\subsection{6. A non-uniform star: Tolman's solution
VII}\label{a-non-uniform-star-tolmans-solution-vii}}

For the uniform star the embedding is a round cap and the tidal field
vanishes. Tolman's solution VII (Tolman 1939) has the density
\(\rho = \rho_c(1 - r^2/R^2)\), which falls to zero at the surface, and
it too is in closed form. Raghoonundun and Hobill (2015) discuss why it
is a reasonable model of a neutron star.

\textbf{Proposition 6.1 (Tolman VII).} \emph{Put \(x = r^2\),
\(a = 8\pi G\rho_c/3\) and \(b = 8\pi G\rho_c/5R^2\). Then
\(g_{rr}^{-1} = Z := 1 - ax + bx^2\). For any static spherical metric
with isotropic pressure, \(\tilde N(x) := N(r)\) obeys}
\[4Z\,\tilde N_{xx} + 2Z_x\,\tilde N_x + \frac{xZ_x - Z + 1}{x^2}\,\tilde N = 0. \tag{6.1}\]
\emph{For Tolman VII the last coefficient is the constant \(b\). With
\(\xi = \int dx/\sqrt Z\), (6.1) becomes
\(4\tilde N_{\xi\xi} + b\tilde N = 0\), and}
\[N = C_1\cos\varphi + C_2\sin\varphi, \qquad \varphi = \tfrac12\ln\big(2\sqrt{bZ} + 2bx - a\big). \tag{6.2}\]
\emph{The logarithm is real: its argument increases with \(x\) and is
positive at the centre whenever \(2GM/R < 24/25\), which holds for every
static star by Buchdahl's bound. The constants follow from
\(N(R) = \sqrt{1 - 2GM/R}\) and \(N'(R) = GM/(R^2\sqrt{1 - 2GM/R})\),
which is \(p(R) = 0\).}

\emph{Proof.} (6.1) is \(N(G^r{}_r - G^\theta{}_\theta) = 0\) written in
\(x\). For \(Z = 1 - ax + bx^2\), \(xZ_x - Z + 1 = bx^2\). Since
\(d\varphi/dx = \sqrt b/(2\sqrt Z)\), \(\varphi = \tfrac12\sqrt b\,\xi\)
up to a constant. With \(N\) and \(N'\) given at \(R\),
\(G^r{}_r = 8\pi Gp\) in (1.2) vanishes there. \(\square\)

\textbf{Example 6.2.} At \(2GM/R = 3/10\) (in units \(G = R = 1\):
\(a = 3/4\), \(b = 9/20\), \(Z(R) = 7/10\)), the pressure from (1.2) is
positive inside and vanishes at the surface, and:

\begin{itemize}
\tightlist
\item
  the factorisation (3.4) holds at
  \(r/R = 0, \tfrac14, \tfrac12, \tfrac34\) to the 40 digits of the
  computation, with \(F\) computed by quadrature;
\item
  the centre's clock runs at \(N(0) = F(0) = 0.6925\), while the tilt
  there is \(1\);
\item
  \(N < N_{\rm tilt}\) at those radii, as Corollary 3.4 requires;
\item
  the embedding is not a round cap:
  \(K_\parallel - K_\perp = 4\pi G(\rho - \bar\rho) = -\tfrac{8\pi G}{5}\rho_c\,r^2/R^2\),
  so the Weyl part of the tidal field (2.4) is
  \(-\tfrac{16\pi G}{15}\rho_c\,r^2/R^2\), nonzero everywhere but at the
  centre.
\end{itemize}

\emph{Checks.} (6.1) from the full Einstein tensor with \(N\) and \(Z\)
arbitrary; the reduction for Tolman VII and the solution (6.2), symbolic
in \(a\), \(b\), \(C_1\), \(C_2\); the matching and \(p(R) = 0\) for
every compactness (\texttt{test\_602} P1). Example 6.2: positivity on a
grid, and the umbilicity defect in exact arithmetic (P2); the
factorisation, \(N \le N_{\rm tilt}\) and the centre's clock at 40
digits (P3); the Newtonian limit (P4, §4).

\hypertarget{where-the-tilt-comes-from}{%
\subsection{7. Where the tilt comes
from}\label{where-the-tilt-comes-from}}

The factorisation has an origin. Take space to be flat Euclidean
four-space {[}W4{]}, with matter on a hypersurface, the leaf, which
advances along its normal. Lorentzian physics is reconstructed from the
Euclidean measure (Osterwalder and Schrader 1973, 1975), and under that
reconstruction the advance becomes the matter's proper time. Einstein's
equations are induced by the same measure, so §§2--6 apply them rather
than assume them. A static observer's clock rate is then the share of
their own advance that lies along the leaf's normal: the cosine of the
angle \(\theta\) between the two normals, in the real plane they span.
On that reading:

\begin{itemize}
\tightlist
\item
  \textbf{Outside all matter the tilt is the whole of it.} For the
  static slice the angle is the tilt of Flamm's embedding, and
  \(\cos\theta = \sqrt{1 - 2GM/r}\) (Lemma 2.1, Corollary 3.3).
\item
  \textbf{The horizon is the quarter turn}, \(\theta = \pi/2\), where
  the leaf is edge-on to the observer's advance and the embedding turns
  vertical. Inside it, \(\sqrt{1 - 2GM/r} = i\sqrt{2GM/r - 1}\): the
  radial direction now lies along the observer's perpendicular, which is
  general relativity's ``\(r\) becomes timelike''. The Lorentzian minus
  sign is this perpendicularity taken twice, \((i\,dt)^2 = -dt^2\)
  {[}W4{]}.
\item
  \textbf{Inside matter the rotation is not the whole of it.} The clock
  runs slower than the tilt by \(F\), the focusing of radial light by
  \(\rho + p_r\) (Theorem 3.2).
\end{itemize}

The same factor reaches rotation. In a slowly rotating star, Hartle's
frame-dragging equation carries the weight
\(j = e^{-(\nu + \lambda)/2}\), and \(j = 1/(N\sqrt{g_{rr}}) = 1/F\)
exactly. So the \(\rho + p\) that slows the clocks below the tilt also
carries the momentum \((\rho + p)(\Omega - \omega)\) that drags frames
{[}R3{]}. In cosmology the same combination makes the expansion rate
fall, \(\dot H - 1/a^2 = -4\pi G(\rho + p)\) for a closed Friedmann
universe. In vacuum the lapse has one geometric source, a rotation in
the plane of the advance. Inside matter it is that rotation times the
focusing, and \(\rho + p\) enters the clocks, the dragging of frames and
the deceleration of the expansion alike.

\hypertarget{summary}{%
\subsection{8. Summary}\label{summary}}

A static star's clocks can be read from two pictures. The embedding of
space gives the tilt, \(\sqrt{1 - 2Gm(r)/r}\), which knows only the mass
inside \(r\). Radial light gives the focusing \(F\), which knows
\(\rho + p_r\) between \(r\) and the surface. Their product is the
lapse. Outside the matter, and wherever the radial tension balances the
energy density all the way out, \(F = 1\) and the embedding alone gives
the clocks; inside a hollow shell the two differ by a constant; the
horizons of Schwarzschild and de Sitter are where it turns vertical.
Inside matter, the clocks always run slower than the embedding's tilt,
and at the centre of a regular star, where the embedding is level, the
whole slowing is focusing. In Newtonian language the tilt is the inner
mass and the focusing is the outer shells. The embedding's bending, as
against its slope, is the tidal field. The uniform star makes all of
this explicit, with Buchdahl's bound as the condition that light inside
the star travels on a positively curved optical sphere.

The statements are for static, spherically symmetric configurations in
the static slicing. The tilt reading needs \(m \ge 0\), so that the
slice embeds in Euclidean space; Theorem 3.2 does not.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

Every displayed result is checked by one of the three scripts deposited
with this paper, tests 600--602, with a run log. Each script states its
claims before computing, prints a verdict for each check, and exits
non-zero on any failure. Together they run 37 checks in about 20
seconds.

Arithmetic is exact symbolic except in \texttt{test\_602}, where the
Tolman VII star's constants, its pressure, the quadrature for \(F\) and
the comparisons are evaluated at 40 significant digits (tanh--sinh
quadrature), and the Newtonian limit is a measured convergence ratio
between two compactnesses.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
where
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
verification
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Lemma 2.1 & §2 & \texttt{test\_600} P1 (symbolic; controls \(m = 0\) and
Flamm's paraboloid) \\
Proposition 2.2 & §2 & \texttt{test\_600} P5 (symbolic, general
anisotropic metric; Schwarzschild control); Tolman VII,
\texttt{test\_602} P2 \\
Lemma 3.1 & §3 & \texttt{test\_600} P2 (symbolic) \\
Theorem 3.2 & §3 & \texttt{test\_600} P3 (symbolic); \texttt{test\_601}
P3; \texttt{test\_602} P3 (40 digits) \\
Corollary 3.3 & §3 & \texttt{test\_600} P4 (four solutions;
Einstein--Maxwell; Einstein static universe as negative control); the
hollow shell, P7 \\
Corollary 3.4 & §3 & \texttt{test\_600} P3; \texttt{test\_601} P3--P4;
\texttt{test\_602} P3 \\
Proposition 4.1; Remark 4.2 & §4 & \texttt{test\_600} P6 (symbolic);
\texttt{test\_601} P7; \texttt{test\_602} P4 (convergence ratio) \\
Proposition 5.1 & §5 & \texttt{test\_601} P1--P3 (background \(R = 6\)
asserted first) \\
Corollary 5.2 & §5 & \texttt{test\_601} P4 \\
Lemma 5.3; Proposition 5.4 & §5 & \texttt{test\_601} P5 (symbolic;
flat-space controls) \\
Remark 5.5 & §5 & \texttt{test\_601} P6 \\
Proposition 6.1 & §6 & \texttt{test\_602} P1 (symbolic) \\
Example 6.2 & §6 & \texttt{test\_602} P2 (exact and sampled), P3 (40
digits) \\
§7: the quarter turn, the minus sign,
\(\sqrt{1 - 2GM/r} = i\sqrt{2GM/r - 1}\) & §7 & {[}W4{]}, its
\texttt{test\_612} P4 \\
§7: \(j = 1/F\) & §7 & {[}R3{]}, its \texttt{test\_620} P1--P4 \\
\end{longtable}

The cited results are Birkhoff's theorem, Buchdahl's theorem (Buchdahl
1959) and Raychaudhuri's equation (e.g.~Wald 1984), used as stated.

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used, under the author's direction, to derive and check results,
search the literature, draft the paper and write and run the
verification scripts. Independent reviews by ChatGPT (OpenAI) and Gemini
(Google) were checked against the scripts, and the points that held were
applied. Every claim is gated by a script here or is a cited result. All
errors remain the author's.

\hypertarget{references}{%
\subsection{References}\label{references}}

Abramowicz, M. A., Andersson, N., Bruni, M., Ghosh, P. and Sonego, S.
(1997). Gravitational waves from ultracompact stars: the optical
geometry view of trapped modes. \emph{Class. Quantum Grav.} \textbf{14},
L189--L194. doi:10.1088/0264-9381/14/12/002.

Abramowicz, M. A., Carter, B. and Lasota, J.-P. (1988). Optical
reference geometry for stationary and static dynamics. \emph{Gen.~Rel.
Grav.} \textbf{20}, 1173--1183. doi:10.1007/BF00758937.

Buchdahl, H. A. (1959). General relativistic fluid spheres. \emph{Phys.
Rev.} \textbf{116}, 1027--1034. doi:10.1103/PhysRev.116.1027.

Flamm, L. (1916). Beiträge zur Einsteinschen Gravitationstheorie.
\emph{Phys. Z.} \textbf{17}, 448--454. English translation,
\emph{Contributions to Einstein's theory of gravitation},
\emph{Gen.~Rel. Grav.} (2015), Golden Oldie,
doi:10.1007/s10714-015-1908-2, with an editorial note by G. W. Gibbons,
doi:10.1007/s10714-015-1907-3.

Herrera, L., Di Prisco, A., Ospino, J. and Fuenmayor, E. (2001).
Conformally flat anisotropic spheres in general relativity. \emph{J.
Math. Phys.} \textbf{42}, 2129. doi:10.1063/1.1364503.
arXiv:gr-qc/0102058.

Jacobson, T. (1995). Thermodynamics of spacetime: the Einstein equation
of state. \emph{Phys. Rev.~Lett.} \textbf{75}, 1260--1263.
doi:10.1103/PhysRevLett.75.1260. arXiv:gr-qc/9504004.

Jacobson, T. (2007). When is \(g_{tt}g_{rr} = -1\)? \emph{Class. Quantum
Grav.} \textbf{24}, 5717--5719. arXiv:0707.3222.

Misner, C. W., Thorne, K. S. and Wheeler, J. A. (1973).
\emph{Gravitation}. W. H. Freeman, San Francisco.

Morris, M. S. and Thorne, K. S. (1988). Wormholes in spacetime and their
use for interstellar travel: a tool for teaching general relativity.
\emph{Am. J. Phys.} \textbf{56}, 395. doi:10.1119/1.15620.

Osterwalder, K. and Schrader, R. (1973). Axioms for Euclidean Green's
functions. \emph{Commun. Math. Phys.} \textbf{31}, 83--112.
doi:10.1007/BF01645738. II, \emph{Commun. Math. Phys.} \textbf{42}
(1975), 281--305. doi:10.1007/BF01608978.

Raghoonundun, A. M. and Hobill, D. W. (2015). Possible physical
realizations of the Tolman VII solution. \emph{Phys. Rev.~D}
\textbf{92}, 124005. arXiv:1506.05813.

Schwarzschild, K. (1916). Über das Gravitationsfeld einer Kugel aus
inkompressibler Flüssigkeit nach der Einsteinschen Theorie.
\emph{Sitzungsber. Preuss. Akad. Wiss. Berlin (Math. Phys.)}, 424--434.
English translation by S. Antoci, arXiv:physics/9912033.

Shankar, K. and Whiting, B. F. (2007). Conformal coordinates of a
constant density star. arXiv:0706.4324.

Tolman, R. C. (1939). Static solutions of Einstein's field equations for
spheres of fluid. \emph{Phys. Rev.} \textbf{55}, 364.
doi:10.1103/PhysRev.55.364.

Visser, M. (1992). Dirty black holes: thermodynamics and horizon
structure. \emph{Phys. Rev.~D} \textbf{46}, 2445.
doi:10.1103/PhysRevD.46.2445. arXiv:hep-th/9203057.

Wald, R. M. (1984). \emph{General Relativity}. University of Chicago
Press, Chicago.

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}R3{]} \emph{Free fall around a slowly rotating star: the meridional
  drift at second order measures the departure from Kerr, and the
  frame-dragging weight is the inverse focusing of radial light}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322819}{10.5281/zenodo.24322819}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\end{itemize}

\end{document}